\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.90in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{28 December 2026\qquad DOI: \href{https://doi.org/10.5281/zenodo.25729878}{10.5281/zenodo.25729878}}

\newcommand{\pom}{\emph{The Principles of Mathematics}}

\usepackage{tikz}
\hypersetup{pdftitle={Two Errors in Russell’s Theory of Circular Order},pdfauthor={C. M. Hong},pdfsubject={DOI: 10.5281/zenodo.25729878},pdfstartview=FitH,pdfkeywords={Bertrand Russell, cyclic order, ternary relations, graph theory, Lean 4}}
\title[Two Errors in Russell's Theory of Circular Order]{Two Errors in Russell's Theory of Circular Order}
\IfFileExists{Two_Errors_in_Russell's_Theory_of_Circular_Order_Lean.zip}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{Two_Errors_in_Russell's_Theory_of_Circular_Order_Lean.zip} >>} file {Two_Errors_in_Russell's_Theory_of_Circular_Order_Lean.zip}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (Two_Errors_in_Russell's_Theory_of_Circular_Order_Lean.zip) /UF (Two_Errors_in_Russell's_Theory_of_Circular_Order_Lean.zip) /Desc (Lean sources, verification log and manuscript) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [(Two_Errors_in_Russell's_Theory_of_Circular_Order_Lean.zip) \effile\space 0 R] >> }%
  \newcommand{\leanarchive}{The Lean archive is embedded in the PDF.}%
}{\newcommand{\leanarchive}{The Lean archive accompanies this paper as a separate ZIP file.}}
\begin{document}
\begin{abstract}
In \S226 of \pom, Russell argues that his local rules force each point of a finite closed series to have exactly two neighbours. A single cyclic walk on $4k+1$ points gives one point $2k$ neighbours, even when each adjacent pair occurs in exactly two triples. We prove that this construction uses the fewest possible points under that restriction. The smallest counterexample has nine points with the restriction and five without it. A second error persists on genuine odd cycles. Even after correcting a printed exponent, Russell's cases miss exactly $x$ vertices when the anchors are $x$ steps apart. We show how to classify every vertex other than the anchors exactly once. The mathematical results are verified in Lean~4.
\end{abstract}
\maketitle
\raggedbottom
\clubpenalty=10000 \widowpenalty=10000 \displaywidowpenalty=10000
\section{The nine-point example}
Read the ten entries
\[
  0,\ 1,\ 2,\ 3,\ 4,\ 0,\ 5,\ 6,\ 7,\ 8
\]
cyclically. Each three consecutive entries give a triple, with the middle entry distinguished. Reversal describes the same triple. Both occurrences of $0$ denote the same point.
\begin{center}
\begin{tikzpicture}[scale=1.65]
\coordinate (p0) at (0,0);
\coordinate (p1) at (-1.35,1.05);
\coordinate (p2) at (-2.95,.70);
\coordinate (p3) at (-2.95,-.70);
\coordinate (p4) at (-1.35,-1.05);
\coordinate (p5) at (1.35,1.05);
\coordinate (p6) at (2.95,.70);
\coordinate (p7) at (2.95,-.70);
\coordinate (p8) at (1.35,-1.05);
\draw[line width=.85pt] (p0)--(p1)--(p2)--(p3)--(p4)--(p0)--(p5)--(p6)--(p7)--(p8)--(p0);
\foreach \i in {1,...,8} \node[circle,fill=white,draw,inner sep=3pt,font=\normalsize] at (p\i) {$\i$};
\node[circle,fill=inkblue,draw=inkblue,text=white,inner sep=3.5pt] at (p0) {$0$};
\end{tikzpicture}

{\small The pairs joined through $0$ are $\{8,1\}$ and $\{4,5\}$.}
\end{center}
Arriving at $0$ from $4$ forces departure to $5$, whereas arriving from $8$ forces departure to $1$. The incoming point determines which pair to use at $0$.

Russell infers that, besides a given neighbour, \textquotedblleft only one other term\textquotedblright\ has the derived relation to the middle \cite[\S226, pp.~236--237]{R}. Here $0$ has four neighbours, $1,4,5,8$, although a single walk visits every point.

Knowing the middle and one extreme determines how to complete a triple. Knowing the middle alone may leave several disjoint pairs of extremes to choose from.

\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Example & Points & Neighbours of $0$ & Triples per adjacent pair\\
\midrule
Cyclic word above & $9$ & $4$ & $2$\\
One walk on $k$ pentagons & $4k+1$ & $2k$ & $2$\\
Midpoints modulo five & $5$ & $4$ & $3$\\
\bottomrule
\end{tabular}
\end{center}
A cyclic listing in which each point occurs exactly once would already supply the global structure Russell seeks to recover from the local rules.

\section{The rules and the sharp bound}
Let $B(a,x,b)$ mean that $x$ is the mean and $a,b$ are the extremes. Russell asks that the mean be \textquotedblleft uniquely determined when the extremes are given\textquotedblright\ \cite[p.~236]{R}. We first take this to mean at most one. In the symmetric finite case without exceptions, the rules are as follows.
\begin{enumerate}
\item All three points differ, and $B(a,x,b)$ implies $B(b,x,a)$.
\item The extremes determine at most one mean. The mean and one extreme determine at most one other extreme.
\item Each point occurs as a mean. From $B(a,x,b)$ one may continue to $B(x,a,c)$ for some $c$, and likewise at $b$.
\end{enumerate}
Write $a\sim x$ if $B(a,x,b)$ for some $b$. Rule 3 gives symmetry and ensures that each mean also occurs as an extreme. We grant an additional condition
\begin{equation}\tag{E}\label{clean}
 B(a,x,b)\quad\Longrightarrow\quad\text{$a$ and $b$ are not neighbours.}
\end{equation}
Each adjacent pair then occurs in exactly two triples, one with each member as mean. Condition \eqref{clean} forbids a third occurrence with the pair as extremes. A non-adjacent pair occurs at most once. Thus even defining adjacency by exactly two joint occurrences yields the same graph.

\begin{theorem}\label{bound}
Under rules 1--3 every degree $d$ is even. With \eqref{clean}, a point of degree $d$ requires at least $2d+1$ points. For every $k\geq1$ equality holds for $d=2k$ in a connected example generated by a single cyclic walk.
\end{theorem}
\begin{proof}
The extreme pairs at $v$ partition its neighbours. Two pairs sharing an extreme coincide by rule 2. Thus $d$ is even.

For the $d$ neighbours $u_i$ of $v$ take $w_i$ with $B(v,u_i,w_i)$. Each $w_i$ differs from $v$ and, by \eqref{clean}, lies outside its neighbourhood. If $w_i=w_j$, uniqueness of the mean gives $u_i=u_j$. This accounts for $1+d+d$ distinct points.

For equality, take $4k$ distinct letters besides $v$ and read the word
\[
  v\,a_1 b_1 c_1 d_1\quad v\,a_2 b_2 c_2 d_2\quad\cdots\quad v\,a_k b_k c_k d_k
\]
cyclically. Use its consecutive triples up to reversal. Each block returns to $v$ along a pentagon, so the graph is connected and $v$ has $2k$ neighbours. At $v$ the pairs $\{d_{j-1},a_j\}$ are disjoint, with indices modulo $k$. Every other mean occurs once. Thus the mean and one extreme determine the other.

The complete list of extreme pairs for index $j$ is
\[
 \{d_{j-1},a_j\},\quad\{v,b_j\},\quad\{a_j,c_j\},\quad
 \{b_j,d_j\},\quad\{c_j,v\}.
\]
None is an edge. Their letter types distinguish the five columns, and the index distinguishes the pairs within each column. This proves uniqueness of the mean and \eqref{clean}, including when $k=1$. The cyclic word supplies continuation.
\end{proof}
\section{What extra assumption is needed?}
\begin{proposition}\label{repair}
Under rules 1--3, every point has exactly two neighbours if and only if each mean occurs with just one unordered pair of extremes. A counterexample requires at least five points. With \eqref{clean} the minimum is nine.
\end{proposition}
\begin{proof}
As the proof of Theorem~\ref{bound} shows, the extreme pairs at $x$ partition its neighbours. Thus $x$ has degree two exactly when it has one such pair. Failure gives at least four neighbours, so there are at least five points in all. Under \eqref{clean}, Theorem~\ref{bound} raises the minimum to nine, attained by the opening example.
\end{proof}
Two disjoint pentagons satisfy the unique-pair condition and \eqref{clean}, so connectedness needs a separate assumption. On a triangle every pair occurs in three triples, violating \eqref{clean}. On a square the opposite vertices $0,2$ have two means, $1$ and $3$, violating rule 2.

\subsection*{If every pair is required to have a mean}
A possible reading of \textquotedblleft uniquely determined\textquotedblright{} includes existence for every pair of distinct extremes. We now impose this stronger reading of rule 2 and return to the original rules without \eqref{clean}.

\begin{proposition}\label{five}
On the residues modulo five set
\[
 B(a,x,b)\quad\Longleftrightarrow\quad a\ne b\quad\text{and}\quad 2x\equiv a+b\pmod 5 .
\]
Rules 1--3 hold, every pair of distinct extremes has a mean, and every point is adjacent to all four others. The five-point bound is attained.
\end{proposition}
\begin{proof}
The formula is symmetric in $a,b$ and $2$ is invertible. For fixed $x$ and $a\ne x$, the unique other extreme is $2x-a$, distinct from both. This gives every adjacency, hence continuation. At $0$ the pairs are $\{1,4\}$ and $\{2,3\}$. Here the assertion that adjacent terms occur together only twice already fails, since they also occur as extremes.
\end{proof}
Under the incidence definition every distinct pair here is adjacent. If one defines adjacency by exactly two joint occurrences, Russell's preliminary assertion about the number of occurrences fails instead. The nine-point example works under either definition.

\section{Exactly how many points are missed?}
Grant an ordinary cycle with $n=2m+1$ vertices. Put $c=0$, $g=x$, where $1\leq x\leq m$. For a third vertex $k$ write $y=d(0,k)$ and $D=d(x,k)$, using
\[
 d(i,j)=\min\{|i-j|,n-|i-j|\},\qquad 0\leq i,j<n.
\]
On \href{https://archive.org/details/principlesofmath01russ/page/237/mode/1up}{p.~237 of the 1903 printing} the first exponent is $y-x$. The $y-z$ in Klement's electronic text is a transcription difference. Both texts print $\tfrac n2-x-y$ in the third case. This exponent is negative under the stated hypothesis $x+y>n/2$. We grant the correction $n-x-y$ before testing the claim that the cases are exhaustive.

For $y>x$ the three tests then read
\[
 D=y-x,\qquad D=x+y\ \ (x+y<n/2),\qquad
 D=n-x-y\ \ (x+y>n/2).
\]
For $y<x$ Russell gives only $D=x-y$. He concludes that for odd $n$ \textquotedblleft this covers all possible cases\textquotedblright\ \cite[\S226]{R}.
\begin{proposition}\label{gap}
Among vertices other than $0,x$, the tests omit exactly the $x$ vertices
\[
  \boxed{\ n-x,\ n-x+1,\ldots,n-1.\ }
\]
For $x=m$ this is the whole opposite side. If we drop $y>x$ from the second and third tests alone, every vertex other than $0,x$ satisfies exactly one test.
\end{proposition}
\begin{proof}
At each radius $1\leq y\leq m$ the two vertices are $y$ and $n-y$. Their distances from $x$ satisfy
\[
 d(x,y)=|x-y|<\min\{x+y,n-x-y\}=d(x,n-y).
\]
Indeed $x,y>0$ and $2\max(x,y)<n$, giving the two strict inequalities. On the first side the tests for $y>x$ and $y<x$ cover every vertex except the anchor. On the other side the second or third test applies whenever $y>x$, since $x+y$ cannot equal $n/2$. For $y=x$ no test applies, and for $y<x$ the strict inequality excludes the sole remaining test. Hence the omissions are precisely $n-y$ for $1\leq y\leq x$. After the repair, exactly one of the two sum tests applies to each $n-y$, since $n$ is odd. The strict inequality excludes both sum tests at $y$ and both difference tests at $n-y$. Thus the repaired cases are exhaustive and disjoint.
\end{proof}

On seven vertices with $x=1$, the omission is $6$. For $x=m$ no radius exceeds $x$, yet Russell selects the first vertex from his third case at radius $m$. The repair puts $m+1$ in that case since $x+m>n/2$ for every allowed $x$.

\section{Scope and verification}
Couturat discusses orientation and the effect of cutting a closed series \cite[pp.~68--76]{C}, while Russell's later account uses separation of couples \cite[ch.~IV]{I}. We examine the finite continuation argument as printed in 1903, since Byrd reports a gap in the surviving manuscript covering Chapter XXVIII \cite[pp.~148--149]{B}. The constructions have parallels in packing sequences \cite{P}, and the distance argument is related to resolving sets on cycles \cite[Lemma 8.1]{M}.

\smallskip\noindent{\footnotesize\textbf{Formal verification.} Lean 4.37.1 checks the constructions, parity, sharp bounds, counterexamples, exact omissions and the disjointness and coverage of the repaired cases in \texttt{Order.lean}. \leanarchive\par}
\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. AI assistance on this paper included developing and checking mathematical arguments, searching the literature, running computations and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\end{document}